\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.78in,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs}
\IfFileExists{microtype.sty}{\usepackage[expansion=false]{microtype}}{}
\usepackage{xcolor}\IfFileExists{pict2e.sty}{\usepackage{pict2e}}{}
\definecolor{ink}{gray}{0}
\definecolor{accent}{gray}{.38}
\usepackage[pdfencoding=auto,bookmarksnumbered,bookmarksopen=false,
 colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=accent]{hyperref}
\hypersetup{pdfauthor={Kevin Cui},pdflang={en-US},pdfdisplaydoctitle=true}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\code}[1]{\texttt{anc/#1.py}}
\newcommand{\E}{\mathbb E}
\newcommand{\cI}{\mathcal I}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\TC}{\operatorname{TC}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\dd}{\mathrm d}
\newcommand{\cV}{\mathcal V}
\newcommand{\cC}{\mathcal C}
\newcommand{\cH}{\mathcal H}
\newcommand{\bbR}{\mathbb R}
\newcommand{\bbN}{\mathbb N}
\newcommand{\cB}{\mathcal B}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\normalfont\bfseries\Large
  \lineskiplimit=2pt\lineskip=2pt \@title\end{center}}
\renewcommand{\@setauthors}{\begin{center}\normalfont\large\authors\end{center}}
\makeatother

\title[Recovering source overlaps]{Recovering source overlaps from\\
divergence near independence}
\author{Kevin Cui}
\date{December 28, 2026}
\hypersetup{pdftitle={Recovering source overlaps from divergence near independence},
pdfsubject={Graphical models, probability and information theory}}
\begin{document}
\begin{abstract}
Each output of a network observes a specified subset of independent
sources. We ask which features of the network can be recovered
from the minimum R\'enyi divergence from a Gaussian target to
a feasible output law. For any fixed order \(1\le\gamma<\infty\)
and any analytic target curve through a product law, the
full asymptotic expansion depends only on the graph joining
outputs that share a source. We prove a factorial
remainder estimate and an exponentially small bound on the cost
of replacing the network by marginal independence constraints.
Conversely, for distinct complementary splits with separately
variable correlations, total degree eight determines this graph
up to exchanges within pairs. Degree seven is insufficient.
Two networks can nevertheless agree to every order and have
leading costs near perfect correlation in an arbitrarily large
ratio given by a Catalan number. We characterize the latter
coefficient by an optimization over finite joint laws and
common functions. It is the same for all divergence orders
from relative entropy to maximum divergence.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Suppose we know the best value of a distributional approximation
problem, but we do not know which sources each output can use.
If we can vary the target near independence, can we infer from
the values which outputs share a source? How much of the
network remains undetermined even with exact values of all
the asymptotic coefficients?

We study this question for a fixed number of outputs. The
sources are independent. Each output is a measurable function
of its assigned sources. Two outputs are adjacent in the
\emph{overlap graph} if their assignments intersect. In the
inverse problem the outputs are grouped into labeled pairs,
and the source sets for the two members of a pair are
complementary. The target pairs are independent, but each
pair has a prescribed internal correlation. A feasible law
has independent endpoints within each pair.

\subsection{An example at order six}

Consider three independent standard normal pairs of common
correlation \(\rho\). Use the following two lists, with
\(12\) denoting the set \(\{1,2\}\).
\[
 \begin{array}{c|ccc}
     \text{three sources}&1\mid23&2\mid13&3\mid12\\
     \text{four sources}&12\mid34&13\mid24&14\mid23
 \end{array}
\]
For a target \(G_\rho\), minimize the second moment
\(\int(\dd G_\rho/\dd P)^2\,\dd P\) over all feasible
laws \(P\). The two lists give, in order,
\begin{align}
 1+3\rho^2-9\rho^4-45\rho^6+O(\rho^8),\label{eq:three}\\
 1+3\rho^2-9\rho^4-237\rho^6+O(\rho^8).\label{eq:four}
\end{align}
The jointly Gaussian optimum is the same in
both cases near zero,
\[
               1+3\rho^2+3\rho^4+7\rho^6+O(\rho^8).
\]
Each list has three splits. Each pair of splits in the second
list has four nonempty intersections, whereas each pair
in the first has only three. This accounts for the first
difference between \eqref{eq:three} and \eqref{eq:four}.

The order-six discrepancy counts missing edges between
pairs. In general, locating the endpoints requires order
eight and separately variable correlations. The following statements summarize the
identification result. Precise formulas and proofs appear
in the indicated sections.

\begin{enumerate}
\item \emph{Direct problem.} For each fixed analytic target curve the graph determines
all coefficients, regardless of how the sources are assigned. In fact the difference of
the optimized divergences is exponentially small in the
inverse perturbation size (Theorem~\ref{th:main}).
\item \emph{Inverse problem.} Among lists of distinct
unordered complementary splits, permit independent changes
of the target correlations. Coefficients through total degree
eight determine the graph, up to exchanging the sides of each
split. There are two graphs on six outputs which agree through
degree seven (Theorem~\ref{th:inverse} and
Figure~\ref{fig:inverse}).
\item \emph{Limit of identification.} For ten pairs, two
designs have identical expansions at every order, even with
separate correlations. At a common correlation tending to
one, their optimal second moments have orders
\((1-\rho)^{-1}\) and \((1-\rho)^{-1/2}\).
Theorem~\ref{th:catalan} generalizes this separation and
Theorem~\ref{th:rate} identifies the strong-correlation
coefficient for an arbitrary list.
\end{enumerate}
These are statements about the value function under
idealized changes of the target. In particular the inverse
result does not give a finite-sample accuracy guarantee.

\subsection{The graph and the two optimization problems}
Let \(\cV=\{1,\ldots,p\}\) be the output vertices.
Each vertex \(v\) can use a nonempty set \(I_v\) of independent
sources. Source \(i\) supplies a random input \(L_i\), which
may itself contain countably many independent variables.
Denote this incidence pattern by \(\cH\) and let
\(\cL(\cH)\) be the laws of
\[
             X_v=f_v((L_i)_{i\in I_v}),\qquad v\in\cV ,
\]
with measurable maps and standard Borel inputs. Outputs will
be finite or real. In the overlap graph \(\Gamma\), vertices
\(v,w\) are joined precisely when \(I_v\cap I_w\ne\emptyset\).
Write \(\cC\) for all nonempty subsets inducing connected
subgraphs, including singletons. Let \(\cI(\Gamma)\) be
all laws for which every marginal \(P_A\) factors over the
connected components of the induced graph on \(A\).
The input sets of different components are disjoint, so
\begin{equation}\label{eq:relax}
                    \cL(\cH)\subseteq\cI(\Gamma).
\end{equation}
The right side uses independence of whole groups of vertices.

Use natural logarithms and a fixed \(1\le\gamma<\infty\).
For the divergence properties used here see \cite{vEH}.
At \(\gamma>1\) set \(\beta=\gamma-1\) and use
\[
 D_\gamma(G\Vert P)=\frac1\beta\ln
 \int(\dd G/\dd P)^\gamma\,\dd P .
\]
At \(\gamma=1\) use relative entropy, and if \(G\not\ll P\)
set the divergence to infinity. For a class \(\cB\) of
laws write \(B_{\cB}(t)=\inf_{P\in\cB}D_\gamma(G_t\Vert P)\).
For a signed measure, \(\|\cdot\|_{\rm var}\) denotes its
total variation norm, and \(\TV\) for probabilities denotes
half the norm of their difference.

\begin{theorem}[Dependence on the graph]\label{th:main}
Let \(G_t\) be Gaussian on \(\bbR^p\) with mean and positive
definite covariance real analytic near \(t=0\), and
\(G_0=R\) the product of standard normal laws.
Fix \(\Gamma\) and \(\gamma\) as above. There are positive
constants \(A,C,c,t_0\) and real coefficients \(b_j\)
depending only on these data and the target curve, with
the following properties. For \(0<|t|<t_0\) and any
incidence pattern giving this graph,
\begin{equation}\label{eq:gap}
 0\le B_{\cL(\cH)}(t)-B_{\cI(\Gamma)}(t)
                                   \le C e^{-c/|t|}.
\end{equation}
For either class, all integers \(n\ge1\) satisfy
\begin{equation}\label{eq:gev}
 \left|B_{\cB}(t)-\sum_{j=0}^{n-1} b_jt^j\right|
                            \le C A^n n!\,|t|^n .
\end{equation}
There is a single law \(Q_t\) realizable by every such
incidence pattern, with
\begin{equation}\label{eq:stable}
 D_\gamma(G_t\Vert P)\ge D_\gamma(G_t\Vert Q_t)
               +c\TV(P,Q_t)^2-C e^{-c/|t|}
                \qquad(P\in\cI(\Gamma)).
\end{equation}
The recursion in Section~\ref{sec:series} computes the
coefficients using only polynomial operations and Gaussian
moments up to each requested degree.
\end{theorem}

In particular any two assignments of common and private
inputs with the same overlap graph have optimum costs
within \(C e^{-c/|t|}\) of one another. We do not claim
convergence of the power series at nonzero \(t\). Taking
\(n\) proportional to \(1/|t|\) with a small enough
proportionality constant in \eqref{eq:gev} gives an
exponentially small error, by \(n!\le n^n\).
For finite alphabets we get an exact statement.

\begin{theorem}[Finite alphabets]\label{th:finite}
On fixed finite alphabets let \(R\) be any strictly positive
product law. Every member of \(\cI(\Gamma)\) sufficiently
close to \(R\) in total variation lies in \(\cL(\cH)\)
for every incidence pattern with this graph.
For every target sufficiently close to \(R\), the two
optimization problems have the same unique minimizing
law. This law and its cost depend real analytically on the
target probabilities near \(R\).
\end{theorem}

\subsection{Relation to earlier work}
A source shared by several outputs is a latent common parent.
Replacing each such parent by the set of its observable
children gives a special case of the marginal graphical
models in \cite{graphs}. In the purely bidirected case the
larger class \(\cI(\Gamma)\) expresses the connected-set
Markov property. The factorization over disconnected sets
is given explicitly by Drton and Richardson \cite[Lemma~4]{DR}.
For the more general nested Markov model see \cite{nested}.
The local comparison of latent and graphical models has
a substantial discrete antecedent. Evans \cite[Section~5]{Evans}
analyzes their tangent spaces at the uniform law and the
local agreement of the models. We use a direct construction
at a positive product law, including nonuniform margins.
In the continuous case an unbounded Gaussian likelihood
ratio precludes applying a small bounded-density construction
on the whole space.

Cumulant coordinates describe independence constraints in
binary models \cite{SZ}. Our coordinates are signed measures,
so they apply to singular competing laws as well. For the
forward problem we combine a tree realization of small kernels,
a stationarity equation with a global comparison inequality,
and Gaussian clipping. Varying the clipping level gives a
summable sequence of analytic increments. The resulting
coefficient recursion is what makes the inverse calculation
possible.

The strong-correlation analysis uses a different set of
tools. The covariance decomposition for independent latent
sources is due to Kela et al.\ \cite{Kela}. We use the
matroid partition theorem \cite{Ed} to group cuts.
The entropy formula links total correlation \cite{W,Austin},
common functions in the sense of G\'acs and K\"orner
\cite{GK}, and the subset entropy conditions familiar
from output statistics of random binning
\cite[Theorem~1]{OSRB}. The proof needs uniform likelihood
control, including on exceptional target words. A covering
argument obtains it without a shared random index.

The companion paper \cite{companion} treats strict separation
from jointly Gaussian competitors at fixed correlations,
weighted strong-correlation costs up to \(O(1)\), the order
transition in \(\gamma\), and pooling penalties. Here we give
the leading-order bounds needed for the inverse problem and
entropy characterization, independently of \cite{companion}.

\section{Coordinates indexed by connected sets}\label{sec:coords}

Write \(R=\bigotimes_{v\in\cV}R_v\) throughout. For any law
\(P\) define signed measures on nonempty sets by
\begin{align}
 m_S(P)&=\sum_{A\subseteq S}(-1)^{|S|-|A|}
                        P_A\otimes R_{S\setminus A},\label{eq:mom}\\
 m_S(P)&=\sum_{\pi\text{ partition of }S}
                       \bigotimes_{B\in\pi}\kappa_B(P).
                       \label{eq:cum}
\end{align}
The empty marginal has mass one, and all tensor products
are placed back in the indicated output coordinates.
The second line defines the cumulant measures recursively.
Integrating out any one coordinate of \(m_S\), and hence
of \(\kappa_S\), gives the zero measure. For the latter
claim use induction on the number of vertices in \(S\).

\begin{lemma}\label{lem:cum}
A law belongs to \(\cI(\Gamma)\) if and only if
\(\kappa_S=0\) for disconnected \(S\). In that case
\begin{equation}\label{eq:poly}
  P_A=\sum_{\mathcal F}
       \left(\bigotimes_{S\in\mathcal F}\kappa_S(P)\right)
           \otimes R_{A\setminus\bigcup\mathcal F},
\end{equation}
where the sum is over families of pairwise disjoint
connected sets contained in \(A\), including the empty
family. For \(P,Q\in\cI(\Gamma)\),
\begin{equation}\label{eq:lin}
 P-Q=\sum_{S\in\cC}(\kappa_S(P)-\kappa_S(Q))\otimes Q_{-S}
                   +E_2,\qquad
 \|E_2\|_{\rm var}\le C_p\TV(P,Q)^2 ,
\end{equation}
where \(-S=\cV\setminus S\), and \(E_2\) has total mass zero.
\end{lemma}

\begin{proof}
For a disconnected \(S\), factorization over its components
makes \eqref{eq:mom} the product of their centered measures.
Expanding those by \eqref{eq:cum} gives all partitions
that stay within components. All proper blocks crossing
components have zero cumulant by induction. The remaining
one-block term must therefore vanish. Inverting
\eqref{eq:mom} and using \eqref{eq:cum} gives
\eqref{eq:poly}. Conversely this sum factors over components.
These formulas involve finitely many sums, projections and
tensor products of measures of bounded norm. Each cumulant
has norm bounded by a constant depending only on \(p\)
and is Lipschitz in \(P\) in variation norm, by induction
and telescoping products. Expand \eqref{eq:poly} about \(Q\).
The part linear in a change on \(S\) sums over all families
in \(-S\), giving exactly the marginal \(Q_{-S}\).
Each remaining term contains at least two differences,
giving the error bound. Total mass follows from centering.
\end{proof}

\subsection{Densities and a realization}
Write \(k_S=\dd\kappa_S/\dd R_S\) when these densities
exist. For any family of functions \(k_S\) centered in
every one of their coordinates, set
\begin{equation}\label{eq:q}
 q_A(k)=\sum_{\mathcal F}\prod_{S\in\mathcal F}k_S,
 \qquad q(k)=q_{\cV}(k),
\end{equation}
with the families of \eqref{eq:poly}. The constant term is
one and the functions \(q_A\) are marginals of \(q\) relative
to \(R\). A nonnegative \(q\) thus gives a probability in
\(\cI(\Gamma)\).

\begin{lemma}\label{lem:tree}
Suppose for \(S\in\cC\)
\[
 k_S(x_S)=\sum_h a_{S,h}\prod_{v\in S}b_{S,h,v}(x_v),
 \qquad |b_{S,h,v}|\le1,\qquad \E_{R_v}b_{S,h,v}=0.
\]
Allow finite or countably many real terms. If
\(\sum_{S\ni v,h}|a_{S,h}|^{1/|S|}\le1\) at every vertex
\(v\), then \(q(k)R\) belongs to \(\cL(\cH)\).
\end{lemma}

\begin{proof}
For each term choose a spanning tree on its connected
vertex set. For every edge assign a fresh independent
uniform sign to any source shared by its endpoints.
Let \(Z_{S,h,v}\) be the product of the edge signs
incident at \(v\), multiplied at a single designated vertex
by the sign of \(a_{S,h}\). For a singleton the empty
product is one. Given all these signs, use at vertex \(v\)
the conditional density
\[
        1+\sum_{S\ni v,h}|a_{S,h}|^{1/|S|}
                        Z_{S,h,v}\,b_{S,h,v}(x_v)
\]
against \(R_v\). It is nonnegative and integrates to one.
Each conditional sample uses an independent extra uniform
variable at any allowed source, so the construction is local.
Averaging the product of the conditional densities, a tree
contributes only if all or none of its vertices select its
term, because a proper nonempty selection leaves a crossing
edge sign unpaired. Each vertex can select only one term.
Thus precisely the disjoint families of \eqref{eq:q} occur.
Absolute convergence justifies the countable expansion.
\end{proof}

On finite alphabets the densities of the cumulants tend
uniformly to zero as \(P\to R\). Expand a centered kernel
in products of coordinate indicators, then replace each
indicator by its centered version. The expansion is unchanged
by centering and has a fixed finite number of terms, all
with coefficients tending to zero. Lemma~\ref{lem:tree}
proves the first assertion of Theorem~\ref{th:finite}.

\section{Solving the stationarity equations}\label{sec:station}

Let \(E_v\) integrate out coordinate \(v\) against \(R_v\).
The projection onto functions of \(S\) centered separately
in every coordinate of \(S\) is
\[
       \Pi_S=\prod_{v\in S}(1-E_v)\prod_{v\notin S}E_v .
\]
All equalities of bounded functions used below hold pointwise,
including at points of zero reference probability.
For a positive bounded weight \(L\) near one, write
\[
 G(L)=\frac{L^{1/\gamma} R}{\int L^{1/\gamma}\,\dd R}.
\]
Multiplication of \(L\) by a positive scalar does not change
this target. For \(q=q(k)\) define
\begin{equation}\label{eq:stat}
 H=L q^{-\gamma},\qquad
          \Pi_S\big[H q_{-S}(k)\big]=0,\qquad S\in\cC.
\end{equation}
The factor \(q_{-S}\) is the marginal on the whole complement.
It occurs because differentiating \eqref{eq:q} in a single
kernel \(k_S\) leaves precisely the disjoint families on
\(-S\). Equations \eqref{eq:stat} will give a global comparison
through \eqref{eq:lin}.

\subsection{Two spaces of bounded functions}
On finite alphabets use the supremum norm. For real outputs
choose bounded functions \(y_v(x_v)\) with \(|y_v|\le1\)
and use power series on the cube in these variables with
norm
\begin{equation}\label{eq:norm}
 \left\|\sum_{a\in\bbN_0^p} f_a y^a\right\|_{\cA}
                         =\sum_a |f_a|\,2^{|a|},
               \qquad |a|=\sum_v a_v .
\end{equation}
Here \(\bbN_0=\{0,1,\ldots\}\). The series are taken as
coefficient arrays and evaluated on the cube. Each coordinate
integration replaces powers by moments of \(y_v\).
In both settings the space is complete, products have norm
at most the product of norms and \(\|E_v\|\le1\).
These assertions follow from absolute summation in
\eqref{eq:norm}. We may use complex coefficients.
The norms control the supremum of the evaluated functions.

\begin{lemma}\label{lem:fixed}
There is a radius \(\eta>0\), depending only on \(p,\gamma\),
such that \(\|L-1\|<\eta\) gives a unique small centered
solution of \eqref{eq:stat} in either space. It is analytic
in \(L\) and satisfies
\[
    \max_{S\in\cC}\|k_S\|+\|q-1\|+\|H-1\|
                                      \le C\|L-1\|.
\]
For real positive weights this solution is feasible for
every realization of \(\Gamma\), shrinking the radius
on fixed finite alphabets if necessary. For two such small
solutions evaluated over the same reference \(R\), even with
different bounded variables \(y_v\), one has
\begin{equation}\label{eq:L1}
 \max_S\|k_S-k'_S\|_{L^1(R_S)}+\|q-q'\|_{L^1(R)}
                               \le C\|L-L'\|_{L^1(R)} .
\end{equation}
The last inequality also holds for complex solutions.
\end{lemma}

\begin{proof}
Use the maximum norm on the family of centered kernels.
Iterate
\[
   \Psi_S(k,L)=k_S+\gamma^{-1}
                      \Pi_S[L q(k)^{-\gamma} q_{-S}(k)] .
\]
At \((k,L)=(0,1)\) this is zero and its derivative in \(k\)
vanishes. Indeed \(\Pi_S\sum_T h_T=h_S\) on centered
increments, and \(\Pi_S\) kills functions supported entirely
outside \(S\). For clarity, the uniform contraction follows
by expanding \(q=1+\sum_T k_T+\) terms of degree at least two.
This polynomial and each marginal have a bounded number
of terms depending on \(p\). In a small ball the binomial
series of \(q^{-\gamma}\) converges absolutely along with
its first two derivatives. Since \(\|\Pi_S\|\le2^p\),
the norm of the derivative of \(\Psi\) in \(k\) is bounded
by \(C(\|k\|+\|L-1\|)\), uniformly in all coordinate
measures. The constant term \(\Psi(0,L)\) has norm
at most \(C\|L-1\|\). Choose a fixed small ball and then
\(\eta\) so the map preserves this ball with contraction
factor at most \(1/2\). The iterations from zero converge
geometrically, and their limit is analytic by local uniform
convergence of the analytic iterations. The same bounds
give the asserted norm estimate.

For \eqref{eq:L1}, use the identical iteration on the
evaluated bounded functions. In a difference of products,
place the single differing factor in \(L^1\) and all other
factors in supremum norm. The projections are bounded on
\(L^1\) by \(2^p\). After the same cancellation of the
linear terms, the difference at fixed \(L\) is bounded by
\[
 C\big(\|k\|_\infty+\|k'\|_\infty+\|L-1\|_\infty\big)
                      \max_T\|k_T-k'_T\|_1 .
\]
The difference at fixed \(k\) is at most \(C\|L-L'\|_1\).
Absorb the first bound for solutions in a sufficiently small
ball and use \eqref{eq:q} for \(q\).

The finite-alphabet realization follows from the indicator
expansion above. For \eqref{eq:norm}, write
\(k_S=\sum_a f_a y_S^a\). Center each monomial in every
coordinate by replacing its factors by
\(y_v^{a_v}-\E y_v^{a_v}\), preserving the sum.
Divide each centered factor by two to have norm at most
one. For \(s=|S|\), the sum of the absolute coefficients
to the power \(1/s\) is now at most
\[
       2\|k_S\|_{\cA}^{1/s}
                 \sum_{a\in\bbN_0^s}2^{-|a|/s}.
\]
It tends to zero with the kernel norm. Apply
Lemma~\ref{lem:tree} after reducing the radius.
\end{proof}

\section{A global comparison from the local equations}\label{sec:stability}

For \(L_0\) in the real neighborhood of Lemma~\ref{lem:fixed}
let \(Q=qR\) be the solution and \(H=L_0 q^{-\gamma}\).
Then \(H\) can be made uniformly as close to one as needed.
For any \(P\in\cI(\Gamma)\) put
\[
       A_P=\int H\,\dd P,\qquad \bar P=HP/A_P .
\]
Stationarity gives
\begin{equation}\label{eq:slack}
        |A_P-A_Q|\le C_p\|H-1\|_\infty\TV(P,Q)^2.
\end{equation}
Indeed each linear term in \eqref{eq:lin} pairs to zero
against \(H\). Integrating over \(-S\) gives the function
whose subsequent coordinate centering is zero in
\eqref{eq:stat}. The signed measure on \(S\) integrates
to zero in each coordinate, so the centering does not
change the pairing. The remainder in \eqref{eq:lin} pairs
against \(H-1\). Pointwise stationarity is important for
singular measures.

\begin{lemma}\label{lem:comparison}
Let \(L>0\) be another weight with \(G=G(L)\) defined,
and let
\[
           \nu=\frac{H^{1-1/\gamma}G}
                          {\int H^{1-1/\gamma}\,\dd G}.
\]
If \(D_\gamma(\nu\Vert\bar Q)<\infty\), then
\begin{equation}\label{eq:compare}
 D_\gamma(G\Vert P)\ge D_\gamma(G\Vert Q)
         +c\TV(P,Q)^2-C D_\gamma(\nu\Vert\bar Q)
                     \qquad(P\in\cI(\Gamma)).
\end{equation}
Here the neighborhood of \(L_0=1\) is chosen small enough,
independently of \(L\). For \(L=L_0\) the error term vanishes.
\end{lemma}

\begin{proof}
For finite values, changing both measures by the indicated
weights gives the exact identity
\begin{align}
 D_\gamma(G\Vert P)-D_\gamma(G\Vert Q)
   &= D_\gamma(\nu\Vert\bar P)-D_\gamma(\nu\Vert\bar Q)
                          +\ln(A_Q/A_P).\label{eq:weight}
\end{align}
At order one this follows by adding and subtracting
\(\int\ln H\,\dd G\). At higher orders the powers of
\(H\) cancel. Boundedness above and below of \(H\) preserves
finiteness in these comparisons. Infinite cost on the left
for \(P\) needs no proof.

The bound \(D_\gamma\ge D_1\ge2\TV^2\) follows by Jensen,
projection to an event and its complement, and the binary
relative entropy bound from its second derivative
\(1/(x(1-x))\ge4\) in the first probability.
Thus \(D_\gamma(\nu\Vert\bar P)\ge
\TV(\bar P,\bar Q)^2-2\TV(\nu,\bar Q)^2\).
The map \(P\to\bar P\) has a uniformly Lipschitz inverse
in variation distance, obtained by weighting by \(1/H\)
and renormalizing. Finally \eqref{eq:slack} bounds the
absolute log term by \(C_p\|H-1\|_\infty\TV(P,Q)^2\).
Absorb it into the positive quadratic term. When \(L=L_0\),
\(\nu=\bar Q\) by definition.
\end{proof}

Taking \(L_0=(\dd G/\dd R)^\gamma\) on a fixed finite
alphabet proves the remaining assertions of
Theorem~\ref{th:finite}. Indeed the exact optimizer \(Q\)
is feasible in every indicated class and the quadratic
bound enforces uniqueness. The expressions for its cost
are analytic near the positive reference probabilities.

\section{Clipping and factorial remainders}\label{sec:series}

Return to the Gaussian curve in Theorem~\ref{th:main}.
Write \(L(t,x)=(\dd G_t/\dd R)^\gamma\).
Its logarithm is a quadratic polynomial in \(x\) whose
coefficients extend analytically to a complex disk about
zero and vanish at zero. The branch for the log determinant
is chosen at the identity. For integers \(j\ge1\) let
\[
  x^{(j)}_v=\max(-\sqrt j,\min(x_v,\sqrt j)),\qquad
       L_j(t,x)=L(t,x^{(j)}).
\]
Apply \eqref{eq:norm} with \(y_v=x^{(j)}_v/\sqrt j\).
Then \(\|\ln L_j(t)\|_{\cA}\le C j |t|\) on a fixed
small complex disk. Consequently \(\|L_j(t)-1\|_{\cA}
\le\exp(Cj|t|)-1\). Choose \(a>0\) small enough so that
Lemma~\ref{lem:fixed} applies for all \(|t|\le a/j\).
Write \(Q_j(t)=q_j(t)R\) for the solutions at real \(t\)
and use the analytic extensions of their densities for
complex \(t\).

\subsection{Removing the clipping for the comparison}
For real \(|t|\le a/j\), Lemma~\ref{lem:comparison}
with \(L_0=L_j(t)\), \(L=L(t)\) gives
\begin{equation}\label{eq:clip}
 D_\gamma(G_t\Vert P)\ge D_\gamma(G_t\Vert Q_j(t))
                      +c\TV(P,Q_j(t))^2-Ce^{-c j}.
\end{equation}
To check the error, the likelihood ratio of \(\nu\) to
\(\bar Q_j\) is \(Y=(L/L_j)^{1/\gamma}\) divided by
its expectation under \(\bar Q_j\).
This unnormalized variable equals one off the event
\(\max_v|X_v|>\sqrt j\), whose probability under \(R\)
is at most \(2p e^{-j/2}\). The clipped weight and the
density of \(\bar Q_j\) relative to \(R\) are bounded
above and below by positive constants. For any fixed
\(u\le 2\max(\gamma,2)\), \(0\le u\), the moment
\(\int Y^u\,\dd R\) is uniformly bounded if \(a\)
is small enough. Indeed
\(|\ln L|\le C|t|(1+\|x\|^2)\).
Cauchy--Schwarz on the exceptional event shows that the
normalizing expectation and the moment of order
\(\max(\gamma,2)\) are \(1+O(e^{-c j})\). This bounds the
required divergence by \(O(e^{-c j})\), using \(D_1\le D_2\)
at order one.

Let \(F_j(t)=D_\gamma(G(L_j(t))\Vert Q_j(t))\).
The same tail bound shows that for either class
\begin{equation}\label{eq:clipvalue}
          |B_{\cB}(t)-F_j(t)|\le C e^{-c j}
                           \qquad(|t|\le a/j,\ t\text{ real}).
\end{equation}
In fact \eqref{eq:clip} compares the infimum to the value
at \(Q_j(t)\), which is itself feasible. In that value
the replacement \(L\to L_j\) affects the two integrals
in the formula below by only \(O(e^{-c j})\).
For order one, the extra log factor is bounded by
\(C(1+\|x\|^2)\), still integrable against the same
Gaussian tail with a smaller exponent.
Choosing \(j=\lfloor a/(4|t|)\rfloor\) proves
\eqref{eq:gap} and \eqref{eq:stable}.

\subsection{Analytic increments}
For complex \(|t|\le a/j\) define the bounded analytic
extensions using the branches of logarithm near one by
\[
 F_j=
 \begin{cases}
 \displaystyle\frac1\beta\ln\int L_j q_j^{-\beta}\,\dd R
    -\frac\gamma\beta\ln\int L_j^{1/\gamma}\,\dd R,&\gamma>1,\\[5pt]
 \displaystyle\frac{\int L_j(\ln L_j-\ln q_j)\,\dd R}
                  {\int L_j\,\dd R}-\ln\int L_j\,\dd R,&\gamma=1 .
 \end{cases}
\]
When \(|t|\le a/(j+1)\), both weights \(L_j,L_{j+1}\)
are uniformly bounded and coincide on the cube of side
\(2\sqrt j\). Their \(L^1(R)\) difference is at most
\(C e^{-c j}\). Apply \eqref{eq:L1} and the uniform
Lipschitz bounds of the scalar analytic functions in a
small complex disk about one. We obtain
\begin{equation}\label{eq:increments}
 \|q_{j+1}-q_j\|_{L^1(R)}+|F_{j+1}-F_j|\le C e^{-c j}.
\end{equation}
This use of \(L^1\) avoids a uniform norm estimate on the
whole, unbounded input space.

Set \(F_0=0,\ \Delta_j=F_j-F_{j-1}\) for \(j\ge1\), and
define
\[
       b_h=\sum_{j\ge1}[t^h]\Delta_j .
\]
Cauchy's estimate on the disk of radius \(a/j\) yields
\(|[t^h]\Delta_j|\le C e^{-c j}(j/a)^h\), so each sum
converges absolutely. In particular \(|b_h|\le C A^h h!\),
using
\(\sum_{j\ge1} e^{-c j}j^h\le C (2/c)^h h!\)
by bounding \((cj/2)^h/h!\le e^{cj/2}\).

For \(J=\lfloor a/(4|t|)\rfloor\), approximate \(B_{\cB}\)
by \(F_J\) as in \eqref{eq:clipvalue}. For \(j\le J\)
the Taylor error of \(\Delta_j\) through degree \(n-1\)
is at most \(2C e^{-c j}(j|t|/a)^n\) by the geometric
series. For \(j>J\) the discarded polynomial of degree
\(n-1\) is bounded in absolute value by
\(C n e^{-c j}(4j|t|/a)^n\), since \(4j|t|/a>1\).
Summing both bounds gives \(C A^n n! |t|^n\), enlarging
\(A\) to absorb \(n\). The exponential error from
\eqref{eq:clipvalue} obeys the same estimate by
\(\exp(x)\ge x^n/n!\) for \(x>0\).
This proves \eqref{eq:gev}.

\subsection{The coefficient recursion}
The coefficient of any fixed order of \(F_j\) converges
to \(b_h\) as \(j\to\infty\). We can compute this limit
without clipping. Work formally with the Gaussian reference,
starting from all \(k_S=0\). Suppose coefficients through
degree \(h-1\) are known, and write \(k^{<h}\) for those
partial series. Set
\begin{equation}\label{eq:rec}
 k_{S,h}=\frac1\gamma[t^h]\Pi_S\left[
    L(t)\, q(k^{<h})^{-\gamma} q_{-S}(k^{<h})
                                      \right],\quad S\in\cC .
\end{equation}
At degree \(h\) the missing kernels would contribute
\(-\gamma k_{S,h}\) to the stationarity equation, as
in Lemma~\ref{lem:fixed}. Thus this recursion solves it
to the next degree. Insert \(q(k)\) into the formula for
\(F_j\), now with the original \(L\), and expand formally.

For each fixed degree the calculation on clipped variables
uses just finitely many additions, multiplications, powers
of scalar series at one, and integrations of polynomials
in the clipped coordinates. Every fixed clipped Gaussian
moment converges to its ordinary counterpart by domination.
Induction in \eqref{eq:rec} therefore identifies the formal
calculation with the coefficient limit proved above.
This completes Theorem~\ref{th:main}. In particular, the
argument does not require convergence of a formal series
of optimizing densities on the whole real space.

\begin{lemma}[Truncating the stationary equations]\label{lem:order}
To compute the optimum through degree \(2n+1\), it is
enough to solve \eqref{eq:rec} for the kernels through
degree \(n\), and then to retain all products of these
kernels in \eqref{eq:q} through the requested degree.
\end{lemma}
\begin{proof}
This is a formal calculation on the coefficients just
identified. Write \(k\) for the stationary series and
\(u=k^{\le n}-k\). The first derivative of the cost in
each centered direction \(u_S\) is a scalar multiple of
\[
       \int u_S L q^{-\gamma} q_{-S}\,\dd R
       =\int u_S\,\Pi_S[L q^{-\gamma}q_{-S}]\,\dd R=0.
\]
This follows by differentiating the disjoint products
in \eqref{eq:q} and then using \eqref{eq:stat}, including
at order one. In the formal Taylor expansion of the cost
at \(k\), every remaining difference term contains at least
two factors from \(u\), hence starts at degree \(2n+2\).
Only finitely many polynomial moments enter any coefficient.
In particular, we do not interpret a truncated series as
a nonnegative density on the unbounded space.
\end{proof}

\subsection{Why the neighborhood matters}
Three outputs with one common source can realize every joint
law. Three outputs with input sets \(12,13,23\) have the
same complete overlap graph. For the latter, any centered
unit-variance outputs satisfy
\[
             \sum_{i<j}\Cov(X_i,X_j)\le 3/2.
\]
Indeed a pair covariance comes only from projections onto
the one shared source, by conditioning on that source.
Bound each by half the sum of the two projected variances.
At any output its two single-source projections are orthogonal
and their variances sum to at most one.
The same bound on the sum of covariances holds for output
signs of arbitrary means by centering, since their variances
are at most one. For a standard Gaussian target with all
three correlations \(9/10\), the sum for the signs is
\(3(2/\pi)\arcsin(9/10)>3/2\), by the uniform planar
angle formula. This rules out even approximation in total
variation by the second incidence pattern. Its optimum
divergence is positive, whereas the common-source cost
is zero. The local result alone gives no graph equivalence
at arbitrary correlations.

\section{Complementary pairs to sixth order}\label{sec:pairs}

Let \(N\ge1\) distinct unordered nontrivial splits of the
same source set be given. For each split the two outputs
\(U_i,V_i\) use the two complementary sets of sources.
Thus their input sets are disjoint. The target consists of
independent centered Gaussian pairs of unit variances and
common correlation \(\rho\), with \(|\rho|<1\).
Write \(B\) for the optimum divergence from this target
to the local laws and \(B^{\rm G}\) for the minimum with
jointly Gaussian outputs. Write
\[
 A_2=\binom N2,\qquad A_3=\binom N3 .
\]
Let \(D\) count the ordered choices of a split \(i\), a
different split \(j\), and one side of \(i\) which meets
\emph{both} sides of \(j\). This is the number of connected
three-vertex sets made of a complete pair and one endpoint
of a different pair. For each unordered pair of distinct
splits, their two-by-two intersection table has either three
or four nonempty cells. If \(Q_4\) counts those with four,
then \(D=2A_2+2Q_4\).

\begin{theorem}[The first incidence correction]\label{th:six}
Set \(\beta=\gamma-1\) for \(\gamma\ge1\) and
\[
 v=\frac{1+\sqrt{1+4\gamma\beta\rho^2}}2,\quad
 s=\frac{v+\beta}{\gamma},\quad r=\frac{\gamma\rho}{v}.
\]
For sufficiently small \(|\rho|\), the independent Gaussian
law with all variances \(s\) minimizes the Gaussian objective.
As \(r\to0\),
\begin{equation}\label{eq:six}
 B-B^{\rm G}
   =-\frac{A_2}{2\gamma}r^4+
     \frac1\gamma\left(A_2-D-\frac{A_3}{\gamma}\right)r^6
      + O(r^8).
\end{equation}
For \(\gamma>1\) the Gaussian power integral is \(C_\gamma^N\),
where
\[
 C_\gamma=\frac{s^\gamma}
 {(1-\rho^2)^{\beta/2}\sqrt{v^2-\beta^2\rho^2}} .
\]
Thus the ratio of the unrestricted power optimum to this
Gaussian value is one plus \(\beta\) times the two displayed
terms in \eqref{eq:six}, up to \(O(r^8)\). At order one
\(B^{\rm G}=-(N/2)\ln(1-\rho^2)\) in this neighborhood.
\end{theorem}

\subsection{The reference Gaussian and its tilted pairs}
We recall the elementary Gaussian comparison for clarity.
After whitening the target for evaluation, a centered Gaussian
competitor gives divergence equal to half the sum over its
whitened covariance eigenvalues \(x\) of
\[
  f(x)=
  \begin{cases}
    (\gamma\ln x-\ln(\gamma x-\beta))/\beta,&\beta>0,\\
    x^{-1}-1+\ln x,&\beta=0 .
  \end{cases}
\]
The domain is \(x>\beta/\gamma\), and a mean displacement
adds a nonnegative quadratic form. These formulas follow
by integration in each eigenvector direction.
The function has unique minimum zero at one, diverges at
both ends and is strictly convex near one. The independent
reference has divergence tending to zero. Consequently any
Gaussian competitor that matches or beats it must have all
eigenvalues in a common convexity interval when \(\rho\)
is small. Average the covariance over independent simultaneous
sign flips of the two entries of each pair. These commute
with the target whitening. The spectral sum cannot increase,
by scalar Jensen in an eigenbasis of the average, first
over the conjugates and then over the squared projections
onto each conjugate's eigenbasis. This removes all cross-pair
blocks. Each pair itself has independent outputs in any
feasible law, so its covariance block was already diagonal.
One may also average each such block with its coordinate
swap. For one independent pair of common variance \(z\)
the two eigenvalues are \(z/(1+\rho)\) and \(z/(1-\rho)\).
Differentiation gives the stationary value \(z=s\) above,
which is in the convexity interval for small \(\rho\).
This proves the asserted minimum, including for nonlinear
realizations with jointly Gaussian output.

Rescale both members of each pair by \(1/\sqrt s\).
This common invertible change preserves the costs and locality.
The reference \(R\) is now the independent standard normal
law. The normalized weight \((\dd G/\dd R)^\gamma\)
divided by its integral is
\begin{align}
 L&=\prod_i l_i,\qquad
 l_i=(1-r^2)^{-1/2}
       \exp\left\{\frac{r U_iV_i-r^2(U_i^2+V_i^2)/2}{1-r^2}\right\}.
 \label{eq:tilt}
\end{align}
Inverting the two-dimensional precision gives correlation
\(r\) and unit variances, and its normalizing determinant
gives \(C_\gamma\). At \(\gamma=1\), \(s=1,r=\rho\).
The rescaled target is analytic near zero in \(r\), because
\(\rho=r/(\gamma-\beta r^2)\).
Equation~\eqref{eq:rec} is unchanged by the scalar
normalization of \(L\) since all lower stationarity
coefficients vanish.

\subsection{Connected terms at degrees two and three}
Write \(\E\) for expectation under \(R\) and define
\[
 e(x)=x^2-1,\quad a_i=U_i V_i,\quad
 b_i=\tfrac12 e(U_i)e(V_i),\quad
 W=\sum_{i<j}a_i a_j,\quad T_3=\sum_{i<j<k}a_i a_j a_k .
\]
Let \(E_{ij}\) be the set of endpoints of split \(i\)
whose allowed sources meet both sides of split \(j\).
Define
\begin{equation}\label{eq:Y}
 Y=-\sum_{i\ne j}\left(b_i+\sum_{x\in E_{ij}}e(x)\right)a_j-2T_3.
\end{equation}
Here \(x\) in the inner sum denotes the corresponding
output variable. Write \(L_h=[r^h]L\). From \eqref{eq:tilt},
\[
 L_1=\sum_i a_i,\quad L_2=\sum_i b_i+W,\quad
 L_3=\sum_i c_i+\sum_{i\ne j} b_i a_j+T_3,\quad
 c_i=\tfrac16(U_i^3-3U_i)(V_i^3-3V_i).
\]
More generally \([r^h]l_i=H_h(U_i)H_h(V_i)/h!\)
for the monic Hermite polynomials
\(\phi H_h=(-1)^h\phi^{(h)}\), with \(\phi\) the standard
normal density. Indeed differentiating the bivariate normal
density in its correlation gives its mixed spatial derivative
as in \cite{Plackett}.
Evaluate repeated derivatives at zero. Integration by parts
gives orthogonality of the different degrees, so \(L_h\)
is orthogonal to all polynomials of total degree less than
\(2h\).

Let \(q\) be the formal optimizing density from \eqref{eq:rec}.
We claim
\begin{equation}\label{eq:q23}
           q=1+\gamma^{-1}(r^2 W+r^3Y)+O_{\rm formal}(r^4).
\end{equation}
The first-order term vanishes, since each \(a_i\) belongs
to a disconnected pair. At degree two all four vertices
of two distinct pairs form a connected graph. Indeed the
two-by-two incidence table has at least three nonempty
cells, which give a connected bipartite graph.
Thus \(W/\gamma\) survives, while \(b_i\) does not.
There are no products of two nonconstant kernels in \(q\)
before degree four.

At degree three the nontrivial projection in \eqref{eq:rec}
is that of \(L_3-L_1 W\). The other possible contribution
is \(L_1[r^2]q_{-S}\). For a set \(S\) of size at least
two it is killed by centering unless \(S\) is contained
in a single complementary pair, which is disconnected.
For a singleton the missing partner in \(a_i\) integrates
to zero, since the marginal term on \(-S\) contains only
complete pairs disjoint from \(S\).
Now \(L_1W=\sum_{i\ne j}a_i^2 a_j+3T_3\), and
\[
                b_i-a_i^2=-1-b_i-e(U_i)-e(V_i).
\]
Each \(c_i\) and each lone \(a_j\) is on a disconnected
pair. The terms \(b_i a_j\) and the complete triples
of pairs are connected. A term \(e(x)a_j\) is connected
exactly when \(x\in E_{ij}\), since it has to meet both
endpoints of \(j\). This proves \eqref{eq:q23}.

\subsection{Evaluating the optimum}
The divergence relative to the reference cost is computed
formally as \(\beta^{-1}\ln\E[L q^{-\beta}]\) at
\(\beta>0\), and as \(-\E[L\ln q]\) at \(\beta=0\).
Write \(X=q-1\). The terms needed through degree six,
before the logarithmic correction at degree eight, are
\begin{equation}\label{eq:obj}
 -\E[L X]+\frac\gamma2\E[L X^2]
               -\frac{\gamma(\gamma+1)}6\E[L X^3].
\end{equation}
Indeed the expected first nonconstant contribution has
degree four. Every coefficient of \(X\) has zero integral,
and the marginal of every complementary pair remains a
product in \eqref{eq:q}. Its two singleton densities
have no terms of degree one, two or three by \eqref{eq:q23}.
Consequently integration of \(X\) against any doubly
centered function of that pair vanishes through degree seven.
In particular the \(L_1\) terms in the linear contribution
and the \(\sum b_i\) part of \(L_2\) there vanish to the
required orders. This argument is an identity of formal
series of marginal densities.

At degree four \eqref{eq:obj} gives
\(-\E W^2/(2\gamma)=-A_2/(2\gamma)\).
At degree six the unknown coefficient \([r^4]X\) cancels
between the first two terms, since
\(\gamma[r^2]X=W\). Also \(\E L_4 W=0\) by degree.
As \(Y\) is the orthogonal projection of \(L_3-L_1W\)
onto its connected supports,
\(\E[(L_3-L_1W)Y]=\E Y^2\). The sixth coefficient is
therefore
\begin{equation}\label{eq:mom6}
 \frac1\gamma\left\{-\frac12\E Y^2
       +\frac12\E L_2 W^2
       -\frac{\gamma+1}{6\gamma}\E W^3\right\}.
\end{equation}
The three moments are
\[
   \E Y^2=2A_2+2D+4A_3,\qquad
   \E L_2 W^2=4A_2+6A_3,\qquad
   \E W^3=6A_3.
\]
For the first, the distinct displayed terms in \eqref{eq:Y}
are orthogonal, with \(\E b_i^2=1\) and \(\E e(U_i)^2=2\).
For the third, the only surviving products of three edges
in \(W\) form a triangle. For the second, the additional
terms from \(\sum b_i\) arise from a doubled edge with
one of its endpoints selected, and \(\E b_i a_i^2=2\).
Substitution into \eqref{eq:mom6} gives \eqref{eq:six}.
Changing every \(V_i\) to \(-V_i\) preserves feasibility
and negates the common correlation, so all odd coefficients
vanish. Theorem~\ref{th:main} with \(n=8\) gives the stated
remainder. This completes the proof of Theorem~\ref{th:six}.
\hfill\(\square\)

\subsection{Reading the coefficient}
At \(\gamma=2\),
\[
 C_2=1+\rho^2+2\rho^6+O(\rho^8),\qquad
                r=2\rho-4\rho^3+O(\rho^5).
\]
For the first list in Section~\ref{sec:intro}, \(N=3\)
and \(D=6\). In the second, \(N=3\) and \(D=12\).
Expanding Theorem~\ref{th:six} gives
\eqref{eq:three}--\eqref{eq:four}. In particular, keeping
only independence inside each pair and admitting all
cross-pair intersections would miss a penalty of
\(192\rho^6+O(\rho^8)\) in the first example.
In fact the graph with all cross-pair edges has no
disconnected induced sets other than the individual
complementary pairs. Its relaxation is exactly the
pair-independence problem.

For the complete list of all splits on \(m\) sources,
\(N=2^{m-1}-1\). Write \(\left\{\begin{smallmatrix}m\\ k\end{smallmatrix}\right\}\)
for the number of partitions of the sources into \(k\)
nonempty unlabeled groups. Then
\[
 Q_4=3\left\{\begin{matrix}m\\4\end{matrix}\right\},\qquad
           4 A_2-D=6\left\{\begin{matrix}m\\3\end{matrix}\right\}.
\]
Indeed four nonempty intersection cells give a partition
into four groups, and the two splits choose two of the
three pairings of these groups. With three cells, they
choose two of the three singleton-versus-rest splits of
the three groups. These choices have no further multiplicity.

For example, all proper products of signs with probabilities
\(2^{-m}(1+\rho\prod_i x_i)\) yield this complete pairing
in their central limit theorem. Distinct products have
nonzero covariance only when their symmetric difference
is the entire set. The four-source design of
Section~\ref{sec:intro} uses only the three indicated
splits out of seven. All expansions keep the dimension
and the finite order fixed.

\section{An inverse theorem at order eight}\label{sec:inverse}

We now allow a different correlation \(\rho_i\) in every
pair. Use the variables \(r_i=\gamma\rho_i/v_i\) from
Theorem~\ref{th:six}, defined separately for each pair.
This coordinate change is analytic and invertible at zero.
The coefficients below are asymptotic coefficients. To
compute them, take \(r_i=t z_i\) and vary the real direction
\(z\). Each coefficient of \(t^h\) is a homogeneous polynomial
of degree \(h\) in \(z\) by \eqref{eq:rec}. Constants in
the proof of Theorem~\ref{th:main} can be chosen uniformly
for \(\max_i|z_i|\le1\), since the analytic log densities
are uniformly bounded in coefficient norm on a common small
disk before multiplication by the quadratic monomials.
Changing the sign of just one \(V_i\) shows that the
polynomials are even separately in every variable.

Label the splits by \(1,\ldots,N\), leaving the two sides
within each split unlabeled. Define
\[
 h_{ij}=|E_{ij}|,\qquad
 h_{i;jk}=|E_{ij}\cap E_{ik}|,\qquad
        \alpha=1/\gamma,\qquad \Delta=B-B^{\rm G}.
\]
Here \(E_{ij}\) is the set of sides of \(i\) meeting both
sides of \(j\) as in \eqref{eq:Y}. The Gaussian minimum near
zero is the sum of the independent pair costs by the same
averaging proof as before. Thus it can be subtracted using
only the supplied correlations and divergence order.

\begin{theorem}[Reconstruction and necessity]\label{th:inverse}
For any family of distinct unordered nontrivial splits
and any fixed \(1\le\gamma<\infty\), the expansion of the
optimum through total degree eight with separate pair
correlations determines the overlap graph on all \(2N\)
outputs, up to exchanging sides within each split.
For distinct \(i,j,k\) the required coefficients are
\begin{align}
 \gamma[r_i^4 r_j^2]\Delta
    &=\tfrac12-h_{ij},\label{eq:find2}\\
 \gamma[r_i^4 r_j^2r_k^2]\Delta
    &=-\tfrac12+4\alpha-\alpha^2
       -(1+4\alpha)(h_{ij}+h_{ik})
       -(4+2\alpha)h_{i;jk}.
       \label{eq:find3}
\end{align}
Degree eight is necessary in general. Conversely two such
families with the same graph up to these exchanges have
identical asymptotic coefficients at all degrees.
\end{theorem}

\subsection{Recovering the graph from the two formulas}
A pair of splits with \(h_{ij}=2\) has all four cross edges.
When \(h_{ij}=1\) there is exactly one missing edge. Its
endpoint on split \(i\) is the unique side outside \(E_{ij}\).
At fixed \(i\), consider all neighbors \(j\) with \(h_{ij}=1\).
For any two of them the missing edges attach to the same
side of \(i\) precisely when \(h_{i;jk}=1\).
Thus \eqref{eq:find3} partitions these neighbors into at
most two classes. Assign the classes to the two sides in
either order. Doing this for every split locates both ends
of every missing edge. The two sides within a pair are
always disjoint. This reconstructs the graph with just the
stated freedom. Conversely the graph determines all orders
by Theorem~\ref{th:main} on each direction, since the
target is unchanged by exchanging the two sides of a pair.

For necessity, compare two lists on four sources.
\[
 \begin{array}{c|ccc}
  \text{first}&1\mid234&2\mid134&3\mid124\\
  \text{second}&1\mid234&12\mid34&123\mid4
 \end{array}
\]
Every two splits in either list have just three cross edges.
All the coefficients through degree seven coincide even with
separate correlations. In fact the fourth coefficient for
any two indices is \(-1/(2\gamma)\) in \(\Delta\), the
sixth coefficients are \eqref{eq:find2} and
\([r_i^2r_j^2r_k^2]\Delta=-1/\gamma^2\), and all other
terms through degree seven vanish. The formulas follow by
retaining the individual labels in \eqref{eq:mom6} as detailed
below. At the middle split the two missing edges attach to
the same side in the first list and to opposite sides in
the second. Hence \eqref{eq:find3} distinguishes the lists.
At \(\gamma=2\), the coefficient of \(r_2^4r_1^2r_3^2\)
in the divergence advantage \(\Delta\) differs by \(-5/2\)
in the order first minus second.

\begin{figure}[tbp]
\centering
\setlength{\unitlength}{1pt}
\newcommand{\nodesforcuts}[1]{%
  \put(20,55){\circle*{4.6}}\put(78,55){\circle*{4.6}}\put(136,55){\circle*{4.6}}%
  \put(20,19){\circle*{4.6}}\put(78,19){\circle*{4.6}}\put(136,19){\circle*{4.6}}%
  \put(20,60){\makebox(0,0)[b]{\small \(U_1\)}}
  \put(78,60){\makebox(0,0)[b]{\small \(U_2\)}}
  \put(136,60){\makebox(0,0)[b]{\small \(U_3\)}}
  \put(20,14){\makebox(0,0)[t]{\small \(V_1\)}}
  \put(78,14){\makebox(0,0)[t]{\small \(V_2\)}}
  \put(136,14){\makebox(0,0)[t]{\small \(V_3\)}}
  \put(78,-6){\makebox(0,0){\small #1}}}
\begin{picture}(156,89)(0,-14)
\color{accent}\linethickness{0.9pt}
\qbezier(20,55)(49,55)(78,55)
\qbezier(78,55)(107,55)(136,55)
\qbezier(20,55)(78,2)(136,55)
\color{black}\nodesforcuts{(a) Three singleton sides}
\end{picture}
\hspace{16pt}
\begin{picture}(156,89)(0,-14)
\color{accent}\linethickness{0.9pt}
\qbezier(20,55)(49,37)(78,19)
\qbezier(20,55)(78,37)(136,19)
\qbezier(78,55)(107,37)(136,19)
\color{black}\nodesforcuts{(b) Three nested sides}
\end{picture}
\caption{The missing \emph{cross-pair} edges in the two
lists of Section~\ref{sec:inverse}. Each column is a split
and \(U_i\) is its first side. The missing edges incident
to split 2 meet the same endpoint in (a) and different
endpoints in (b). The within-pair nonedges are omitted.}
\label{fig:inverse}
\end{figure}

\subsection{The homogeneous calculation}
To prove the coefficient formulas, give \(a_i,b_i,c_i\)
in the expansion of \(L\) the weights \(r_i,r_i^2,r_i^3\)
respectively. In what follows \(L_j\) denotes the full
homogeneous polynomial of degree \(j\) in the \(r_i\),
including the powers of the variables. Use
\[
 W=\sum_{i<j}r_i r_j a_i a_j,\qquad
 D_{ij}=b_i+\sum_{x\in E_{ij}}e(x),\qquad
 Y=-\sum_{i\ne j}r_i^2 r_j D_{ij}a_j
                 -2\sum_{i<j<k} r_i r_j r_k a_i a_j a_k .
\]
Equation~\eqref{eq:mom6} applies with these homogeneous
polynomials. At \(r_i^4r_j^2\) the three moments
\(\E Y^2,\E L_2W^2,\E W^3\) have coefficients
\(1+2h_{ij},2,0\), respectively. At \(r_i^2r_j^2r_k^2\)
they have coefficients \(4,6,6\), respectively. This proves
\eqref{eq:find2} and verifies the lower-degree statements.

Let \(\Pi=\sum_{S\in\cC}\Pi_S\) denote the orthogonal
projection onto the connected supports in \(L^2(R)\), and
put \(d=(1+\alpha)/2\). The optimized density through degree
four is \(1+\gamma^{-1}(W+Y+Z)\), where
\begin{equation}\label{eq:Z}
 Z=\Pi\left(L_4-L_2 W-L_1 Y+d W^2\right).
\end{equation}
Indeed the fourth homogeneous term of \(L q^{-\gamma}\)
before subtracting \(\gamma[q]_4\) is the expression
inside the projection. In \eqref{eq:stat}, the lower
score terms at degrees one and two are sums of \(a_i\)
and of \(b_i\) with their respective weights. Their products
with \([q_{-S}]_3\) and \([q_{-S}]_2\) make no contribution.
Only a singleton \(S\) could survive centering, and the
opposite endpoint cannot occur alone in \([q_{-S}]_2\).
In \([q_{-S}]_3\) it can occur in a centered square with
a further complete pair whose mean is zero. Moreover
any product of two disjoint degree-two kernels has connected
support, since it is made of complete pairs. Thus
\([q]_4\) itself has only connected supports. This proves
\eqref{eq:Z}. The degree-five density also has only connected
supports. The only possible product uses a disjoint degree-two
and degree-three kernel, both containing a complete pair,
so their union is connected.

Lemma~\ref{lem:order} allows the calculation through
degree eight to use just the kernels through degree four.
For \(\beta>0\), let \(R_8\) be \(\gamma/\beta\) times
the homogeneous degree-eight part of the power ratio
\(\E L q^{-\beta}\). At \(\beta=0\) use the degree-eight
term of \(-\E L\ln q\). Expansion gives
\begin{align}
 R_8={}&-\tfrac12\E Z^2
 +\tfrac12\E\left(L_4 W^2+2L_3 W Y+L_2 Y^2\right)
 \label{eq:R8}\\
 &-\frac{1+\alpha}{6}\E\left(L_2 W^3+3L_1 W^2 Y+3W Y^2\right)
   +\frac{(1+\alpha)(1+2\alpha)}{24}\E W^4 .\nonumber
\end{align}
To see the cancellation, the linear terms against \(L_1\)
and the single-pair part of \(L_2\) vanish to the needed
orders by the product marginals. The degree-six density
coefficient cancels against \(W\) from the quadratic term.
The degree-five coefficient pairs against \(L_3-L_1W-Y\),
which is orthogonal to every connected support. Terms
with \(L_5Y\) or \(L_6W\) vanish by polynomial degree.
Completing the square in the degree-four coefficient using
\eqref{eq:Z} leaves \(-\E Z^2/2\). The other terms are
the quadratic, cubic and quartic contributions displayed
in \eqref{eq:R8}. The same expansion at \(\gamma=1\)
follows by the Taylor series of the logarithm.

\subsection{Extracting the three-index coefficient}
Use the order \(i,j,k\) for exponents, and abbreviate
\(h=h_{ij}+h_{ik}\), \(z=h_{i;jk}\).
Denote by \([422]\) extraction of \(r_i^4 r_j^2 r_k^2\),
setting the other parameters to zero.
The moment table for \eqref{eq:R8} is
\[
\begin{array}{c|r}
 \text{moment}&[422]\\\midrule
 \E Z^2 &12+44d^2+(20d-2)h+8z\\
 \E L_4 W^2&4\\
 \E L_3 W Y&-14-2h\\
 \E L_2 Y^2&26+8h+4z\\
 \E L_2 W^3&66\\
 \E L_1 W^2Y&-56-10h\\
 \E W Y^2&18+8h+4z\\
 \E W^4&54
\end{array}
\]
Here are details of the computation. Put
\(F_{ij}=D_{ij}-b_i\) and \(S_i=e(U_i)+e(V_i)\).
Then
\[
 \E a_i^4=9,\quad \E a_i^2 b_i=2,\quad
 \E a_i^2 F_{ij}=2h_{ij},\quad
 \E D_{ij}D_{ik}=1+2z .
\]
Writing subscripts on \(Z\) for its exponent triples,
the entries needed for the first row are
\begin{align*}
 Z_{211}&=(D_{ij}+D_{ik}+2d a_i^2)a_j a_k,\\
 Z_{310}&=(c_i+a_i F_{ij})a_j,\qquad Z_{400}=0,\\
 \E[Z_{220}\mid U_i,V_i]&=F_{ij}+(d-1)S_i .
\end{align*}
The last conditional expectation deletes the disconnected
two-endpoint term on pair \(i\). These identities follow
by substituting into \eqref{eq:Z}. The four products to
count are \(Z_{211}^2\), \(2Z_{220}Z_{202}\),
\(2Z_{310}Z_{112}\) and \(2Z_{301}Z_{121}\).
Their expectations, combining the last two, give
\[
 (4+2h+4z+16d+8dh+36d^2)
 +(4z+4(d-1)h+8(d-1)^2)+8dh .
\]
For the remaining rows, expanding \(W\) uses just its
three edges. In \(\E L_4 W^2\) the only matching degrees
are \(211\) on both factors. In \(\E L_3 W Y\) the
edges \(ij,ik,jk\) contribute \(-6-2h_{ik},-6-2h_{ij},-2\).
For \(\E W Y^2\) the same edges contribute
\(8+8h_{ik},8+8h_{ij},2+4z\), and the extra part of
\(L_2\) contributes eight in \(\E L_2 Y^2\).
For \(\E L_2 W^3\) the contributions from \(b_i\) and
edges \(ij,ik\) are \(12,27,27\). For \(\E L_1 W^2Y\)
the singleton \(i\) contributes \(-44-4h\) and the other
two together contribute \(-12-6h\).
Finally the two doubled edges through \(i\) give
\(6\E a_i^4=54\) in \(\E W^4\).

Substituting \(d=(1+\alpha)/2\) gives
\[
 [422]R_8=-\tfrac14+\tfrac{15}{4}\alpha-\alpha^2
                   -(1+4\alpha)h-(4+2\alpha)z .
\]
Passing to \(\gamma\Delta\) subtracts
\((1-\alpha)/4\) from this coefficient, from half the
square of the degree-four power correction in the logarithm.
At \(\gamma=1\) this subtraction is zero.
This proves \eqref{eq:find3} and Theorem~\ref{th:inverse}.
\hfill\(\square\)

\subsection{What the inverse result identifies}
Only terms involving two or three split labels are needed.
For a triple, contributions with fewer labels can first
be removed by setting one or more variables to zero and
using inclusion and exclusion. At degree eight the residual
is \(r_i^2r_j^2r_k^2\) times a linear form in
\(r_i^2,r_j^2,r_k^2\). Three directions proportional to
\((2,1,1),(1,2,1),(1,1,2)\) recover its three coefficients,
since the matrix with diagonal four and off-diagonal one
is invertible. This is a noiseless asymptotic statement.
It supplies no uniform precision guarantee for fitting
eighth-order terms from finitely many observations.

The reconstruction concerns which outputs can share a
source. For example duplicating a source with identical
incidence leaves the graph and the whole feasible law class
unchanged, since the two inputs may be grouped into one.
The method does not identify underlying source names,
counts or individual incidence sets. Heterogeneous pair
parameters in this section describe the Gaussian distributional
problem. The parity family in a single sign table supplies
only a common parameter and need not permit these independent
probes.

\section{The same expansion at every order, different singular limits}
\label{sec:strong}

We return to a common correlation \(\rho\) and write
\(\delta=\sqrt{1-\rho}\). We give a general rank formula
for Gaussian competitors on an arbitrary list of splits.
It lets us build examples where every coefficient recovered
in the preceding sections agrees, but the ratio of the
two strong-correlation costs is as large as desired.

\subsection{Two quantities of a list of splits}
Let the sources be \([m]\). Orient each split by taking
the side that avoids source \(m\) as its first side.
Let \(b_i\) be its incidence row in \(\{0,1\}^{m-1}\).
For a nonempty sublist \(F\), let \(d(F)\) be the rank
over the reals of the corresponding rows. Let \(c(F)\)
be the number of distinct membership patterns of the
sources on these splits, counting the last source's zero
column. Define
\begin{equation}\label{eq:rank}
        \lambda=\max_F\frac{|F|}{c(F)-1},\qquad
        \tau=\max_F\frac{|F|}{d(F)} .
\end{equation}
Since \(d(F)\le c(F)-1\), we have \(1\le\lambda\le\tau\).
The rank is independent of the convention for the last
source. It is the dimension of the span of the indicator
rows modulo the all-ones vector. Complementation negates
a row in this quotient. Repeated labeled copies of a split
are allowed throughout this section.

\begin{theorem}[Bounds from a split list]\label{th:rank}
For a fixed list of splits, as \(\delta\downarrow0\),
\begin{align}
 \lambda\ln(1/\delta)-O(1)&\le B\le\tau\ln(1/\delta)+O(1),
                         \label{eq:genBound}\\
 B^{\rm G}&=\ceil{\tau}\ln(1/\delta)+O(1).
                         \label{eq:genGaussian}
\end{align}
The bounds extend to all \(1\le\gamma\le\infty\), uniformly
in the order, with \(D_\infty\) the log essential supremum
of the likelihood ratio. For \(s\) copies of a fixed list
using the same sources the two parameters in \eqref{eq:rank}
are \(s\lambda,s\tau\).
\end{theorem}

The proof below isolates the bounds used in the separation
example. For a tuple \(Y\) of jointly distributed inputs write
\[
             \TC(Y)=D_1(P_Y\Vert\textstyle\bigotimes_jP_{Y_j})
                   =\sum_j I(Y_j;Y_{<j}).
\]
On finite alphabets this equals \(\sum_jH(Y_j)-H(Y)\).
We use the chain rule formulation \cite{Austin} for more
general inputs to avoid differences of infinite entropies.

\subsection{Proof of the rank bounds}
\begin{proof}[Proof of Theorem~\ref{th:rank}]
For the unrestricted lower bound project onto any nonempty
sublist \(F\). Merge sources with identical incidence columns
there, leaving \(a=c(F)\) independent inputs with product
law \(\mu\). Denote by \(P\) the projected candidate,
\(G\) its target and \(f\) the full output map for these
\(a\) inputs. For finite relative entropy define
\[
    \frac{\dd\nu}{\dd\mu}=\frac{\dd G}{\dd P}\circ f.
\]
Under \(\nu\), the input tuple \(Y\) generates exactly \(G\).
The chain rule gives \(\TC(Y)\le D_1(\nu\Vert\mu)=D_1(G\Vert P)\).
Let \(W\) have entries \(\lfloor U_i/\delta\rfloor\),
\(i\in F\). By the chain rule and enlargement of the first
argument of mutual information,
\begin{align*}
 H(W)&\le\sum_{j=1}^a I(Y_{>j};Y_j\mid Y_{<j})
                 +\sum_{j=1}^a H(W\mid Y_{-j})\\
     &\le(a-1)\TC(Y)+\sum_{j=1}^a H(W\mid Y_{-j}).
\end{align*}
Indeed the first sum equals
\(\sum_j I(Y_j;Y_{-j})-\TC(Y)
=(a-1)\TC(Y)-\sum_j\TC(Y_{-j})\).
Each quantization bin has probability at most
\(\delta/\sqrt{2\pi}\), and the first sides are independent
under the target. Thus
\(H(W)\ge |F|\ln(1/\delta)\).
Deleting one source leaves one endpoint of every pair
observable. The difference of the two quantizations has
expected absolute value at most \(1+\sqrt2\), using
\(\E_G(U_i-V_i)^2=2\delta^2\). Comparison with the mass
function \(2^{-|z|}/3\) on the integers bounds the entropy
of this difference uniformly, and also proves finiteness
of \(H(W)\) at each fixed \(\delta\). Hence the deletion
terms are \(O(1)\). Maximizing over \(F\) and using
\(D_1\le D_\gamma\) proves the lower bound.

For the Gaussian lower bound it suffices to take a sublist of
size \(l\) and rank \(d\) with \(r=\ceil{l/d}=\ceil{\tau}\).
For these pairs let \(T,S\) denote the target and candidate
covariances, \(X=T^{-1/2}ST^{-1/2}\), and \(x\) the least
eigenvalue of \(X\). Singular candidates have infinite
cost. The covariance decomposition \cite{Kela} writes \(S\)
as a sum of positive semidefinite contributions supported on
the outputs of individual sources. Indeed, project a centered
output vector onto the orthogonal components of the independent
inputs indexed by nonempty subsets, by inclusion and exclusion
of conditional expectations. Each such component uses only
outputs observing the entire subset, so its covariance can be
assigned to any member of that subset.

Apply the difference map to the contributions to write
\(H=\Cov(U-V)=\sum_j H_j\). For first-side selectors \(D_j\)
(diagonal matrices of zeros and ones) this gives
\(\Cov(U)=\sum_{j<m}D_jH_jD_j\). The \(D_j\)'s span a space
of dimension \(d\) by equality of row and column ranks.
The images under these matrices of the first \(r-1\)
eigenvectors of \(H\) span fewer than \(l\) dimensions.
On a perpendicular unit vector the variance of \(U\) is
at most \((m-1)\lambda_r(H)\) and at least \(x\), since
\(S\succeq xT\). Eigenvalues are ordered decreasingly.
The differences divided by \(\sqrt2\,\delta\) have identity
target covariance, so their whitened matrix is a compression
of \(X\). Hence
\[
      \lambda_r(X)\ge\lambda_r(H)/(2\delta^2)
                      \ge x/(2(m-1)\delta^2).
\]
Use the order-one spectral formula of Section~\ref{sec:pairs}
for the first \(r\) eigenvalues and the last one. As
\(r\le l<2l\) and \(x^{-1}+(r+1)\ln x\) is bounded below,
these give \(D_1\ge r\ln(1/\delta)-O(1)\).

For the Gaussian upper bound partition the rows into
\(\ceil{\tau}\) independent sublists by
the matroid partition theorem of Edmonds \cite{Ed}.
Indeed the partition criterion is \(|F|\le\ceil{\tau} d(F)\)
for every sublist. In a batch of independent rows
let every source have an independent standard normal \(Z_j\).
For a first side \(A_i\), generate
\[
         U_i=\sum_{j\in A_i} Z_j,\qquad
         V_i=-\sum_{j\notin A_i} Z_j+\delta\eta_i ,
\]
where the independent standard normals \(\eta_i\) come
from source \(m\). Use fresh inputs between batches.
In coordinates \((U,(U-V)/\delta)\) the target covariance
is uniformly positive definite and bounded. The incidence
rows padded by zero in the last column, together with
the all-ones row, have full row rank. Thus the candidate
covariance is bounded below by a fixed positive multiple
of the identity. Explicitly a linear combination with
coefficients \(x,y\) has variance
\(\|F_*^\top x+\delta^{-1}(\sum_i y_i)\mathbf1\|^2+\|y\|^2\)
for the padded incidence matrix \(F_*\). Its determinant
is \(O(\delta^{-2})\) per batch by the Schur complement,
since the difference block is the identity plus a rank-one
matrix of size \(O(\delta^{-2})\).
Rescale by a fixed constant so the candidate covariance
dominates the target. The maximum divergence is then half
the log determinant ratio, giving one \(\ln(1/\delta)\)
per batch.

Finally choose a prime \(p_0\) larger than the absolute values
of all nonzero minors of the incidence matrix. Each real
independent row list remains independent over
\(\mathbb F_{p_0}\). Repeat every row
\(b=\lfloor\log_{p_0}(1/\delta)\rfloor\) times and partition
into \(\ceil{b\tau}\) independent batches by the same criterion.
Indeed a sublist with repeated rows has size at most \(b\)
times that of its underlying set and has unchanged rank.
Take fresh independent uniform field elements at the sources
for each batch and use their sum on the first side and
the negative sum on the other. First-side digits are
independent uniform within the batch. The total sum is
independent of them by the last source, and its vanishing
makes all digits in the batch agree. All labels of size
\(M=p_0^b\) therefore match with mass \(p_0^{-\ceil{b\tau}}\),
with independent uniform common labels on that event.

Since \(1/(p_0\delta)<M\le1/\delta\), we can turn these
labels into real outputs with bounded additional cost.
Map the line to
\((0,1)\) by \(z=\Phi(x/2)\), where \(\Phi\) is the standard
normal distribution function. For \(\rho\ge0\), the transformed
target density is at most
\((4/\delta)\exp[-3\pi(z-z')^2/(2\delta^2)]\).
Its prefactor is \(4/(\delta\sqrt{1+\rho})\).
In its negative log the coefficients of \((x+y)^2\)
and \((x-y)^2\) are respectively
\(1/(4(1+\rho))-1/16\) and \(1/(4\delta^2)-1/16\).
Use \(|z-z'|\le |x-y|/(2\sqrt{2\pi})\).
For label \(j\) use independent endpoint densities proportional
to \(\exp[-M^2(z-(j+1/2)/M)^2]\) on \((0,1)\).
In the common-label mixture, keeping the center nearest the
midpoint gives a lower bound
\((M/(\pi\sqrt e))\exp[-M^2(z-z')^2/2]\).
Indeed each normalizing integral is at most \(\sqrt\pi/M\)
and the center is within \(1/(2M)\) of the midpoint.
Thus the target-to-mixture ratio is at most
\(4p_0\pi\sqrt e\). Pulling back to the line and multiplying
over the pairs gives a maximum divergence at most
\(\ceil{b\tau}\ln p_0+N\ln(4p_0\pi\sqrt e)\).
This proves \eqref{eq:genBound}.
For \(s\) repeated copies both parameters multiply by \(s\).
Use the same repetition argument and take all copies of
a maximizing sublist.
\end{proof}

\subsection{Two families with every cross edge}
\begin{theorem}[Identical expansions, different leading costs]\label{th:catalan}
For each \(q\ge2\), let \(N=\binom{2q-1}{q}\). Consider
the following two arrangements of \(N\) pairs.
\begin{enumerate}
 \item Take all unordered equal-size splits of \(2q\) sources.
 \item Take \(N+2\) sources labeled \(0,1,\ldots,N,\infty\).
 The first side of pair \(i\) is \(\{0,i\}\), and its
 second side contains all other sources.
\end{enumerate}
For any fixed finite order the two optimal costs have
identical expansions at independence through every degree,
even for separately varying pair correlations.
At strong common correlation, for the respective costs,
\begin{align}
  B_{\rm equal}&=
     \frac1q\binom{2q-2}{q-1}\ln(1/\delta)+O_q(1),
       & B_{\rm second}&=\ln(1/\delta)+O_q(1).
                 \label{eq:Catalan}
\end{align}
The same coefficients hold for Gaussian competitors.
The strong-correlation estimates are uniform from relative
entropy to maximum divergence.
\end{theorem}

\begin{proof}
Distinct equal-size splits have all four intersections
nonempty. An empty intersection would identify one side
with the complement of the other, making the splits identical.
In the second arrangement, \(0,\infty,i,j\) witness the
four intersections for splits \(i,j\).
Thus both graphs consist of all edges except the \(N\)
within-pair edges. Theorem~\ref{th:main} applies, and the
Gaussian values are even exactly equal in a neighborhood
by the averaging proof of Theorem~\ref{th:six}.

In the second arrangement the incidence rows have a private
identity column for each pair, so \(\lambda=\tau=1\).
For the first arrangement put \(d=2q-1\).
Its rows are all weight-\(q\) binary rows of length \(d\).
They span \(\bbR^d\), since replacing one element by another
gives all coordinate differences and a row has nonzero sum.
Choose a basis of \(d\) rows and uniformly permute its
columns. Each of the \(N\) rows occurs with probability
\(d/N\) by symmetry. The intersection with a fixed sublist
\(F\) has expected size \(d|F|/N\) and size at most
\(d(F)\) in every realization. This proves \(\tau=N/d\).
All \(2q\) sources have distinct columns, so the complete
list gives \(\lambda\ge N/d\), proving equality. Finally
\[
  \frac{N}{d}=\frac1q\binom{2q-2}{q-1}
     =\binom{2q-2}{q-1}-\binom{2q-2}{q-2}
\]
is an integer, the Catalan number of index \(q-1\).
Apply Theorem~\ref{th:rank}.
\end{proof}

For \(q=3\) there are ten pairs. At squared loss one
optimum power integral is of order \(\delta^{-2}\) and
the other of order \(\delta^{-1}\).
For \(q=4,5,6\) the first coefficients in
\eqref{eq:Catalan} are \(5,14,42\), respectively, while
the second remains one. In general the first coefficient
is unbounded, since successive Catalan numbers have ratios
\(2(2q-1)/(q+1)\). For fixed \(\gamma>1\), writing
\(C_{q-1}^{\rm Cat}\) for that coefficient, the ratio
of optimal power integrals has order
\(\delta^{-(\gamma-1)(C_{q-1}^{\rm Cat}-1)}\).

These examples distinguish two kinds of information.
All weak-correlation coefficients together identify only
the graph in the sense of Theorem~\ref{th:inverse}.
At strong correlation, which collections of outputs have
one and the same source can change the leading cost.
For general lists with \(\lambda<\tau\),
\eqref{eq:genBound} leaves the unrestricted leading
coefficient undetermined. A small example on six sources
has first sides \(123,145,124,135\). Their indicator rows
satisfy \(b_1+b_2=b_3+b_4\), and any three are independent.
One row distinguishes two column patterns, two rows four,
and three or four rows all six. Thus \(\lambda=1\),
\(\tau=4/3\) and the Gaussian leading coefficient is two.
The next section proves existence of the unrestricted
coefficient and gives its entropy formula. Section~\ref{sec:packing} then improves the
lower bound for this example to \(8/7\).

\section{A common entropy rate for all strong-correlation orders}
\label{sec:rate}

When the two bounds in \eqref{eq:genBound} differ, we can
still prove existence of the leading coefficient. It has
a variational description involving only finite random
variables. In this section \(K\) is the number of labeled
pairs in any fixed nonempty list of splits, with repetitions
allowed. The input variables in the entropy formula have
an arbitrary joint law. Their total correlation measures
the cost of replacing that law by independent inputs.

For a positive integer \(b\) let \(F_\gamma(b)\) be the
optimal divergence with the same input restrictions when
the target consists of \(K\) independent uniform \(b\)-bit
labels duplicated on both sides of their splits. Use natural
units for this divergence, and set \(F_\gamma(0)=0\).
For finite, possibly dependent inputs \(Y_1,\ldots,Y_m\)
let \(W_i\) be a finite label recoverable deterministically
both from \(Y_{A_i}\) and from \(Y_{A_i^c}\).
For \(W=(W_1,\ldots,W_K)\) put
\[
  R_*(W)=\min_{\emptyset\ne F\subseteq[K]}
                  \frac{H(W_F)}{|F|},\qquad
  \chi=\inf_{Y,W:\,R_*(W)>0}\frac{\TC(Y)}{R_*(W)} .
\]
The labels in this infimum can be dependent, have different
alphabets and have nonuniform distributions.

\begin{theorem}[An entropy formula valid at every order]\label{th:rate}
Uniformly in \(1\le\gamma\le\infty\) and \(0\le\rho<1\), with
\(b=\lfloor\log_2(1/\delta)\rfloor\),
\begin{align}
 -K\ln12\ \le\ B_\gamma(\rho)-F_\gamma(b)
     &\le K\ln(8\pi\sqrt e),\label{eq:sameorder}\\
 |B_\gamma(\rho)-F_1(b)|&\le C_K\ln(b+2),\label{eq:uniformrate}\\
 \lim_{\rho\uparrow1}\frac{B_\gamma(\rho)}{\ln(1/\delta)}
      &=\lim_{b\to\infty}\frac{F_\gamma(b)}{b\ln2}
        =\inf_{b\ge1}\frac{F_1(b)}{b\ln2}=\chi.
        \label{eq:rate}
\end{align}
Here \(B_\gamma\) denotes the general local optimum at the
indicated order. In particular \(\lambda\le\chi\le\tau\).
\end{theorem}

\subsection{Covering the exceptional labels}
The following device turns good likelihood ratios on a
fraction of the matching words into a uniform guarantee.
Suppose a feasible finite law puts probability at least
\(e^{-c_0}/D\) on each duplicated word in a set of fraction
\(p>0\) among the \(D=2^{Kb}\) possible target words.
Take \(L=\lceil(1+\ln D)/p\rceil\) lists of permutations,
one permutation of the label alphabet per split in each
list. The two endpoints of a split use the same permutation
within a list. The images of the good words can cover all
words. In fact for independent uniform choices, a fixed word
is missed with probability \((1-p)^L\) and the union bound
is less than one.

Fix covering lists. At each of the \(2K\) endpoints draw
an independent uniform index in \([L]\) using fresh local
randomness, and relabel by the indicated permutation. Every
target word is covered by at least one list. The event
that all indices equal that particular list has probability
\(L^{-2K}\), so the new maximum divergence is at most
\(c_0+2K\ln L\). This argument does not require a common
random index.

\begin{lemma}\label{lem:cover}
For every fixed list,
\[
   0\le F_\infty(b)-F_1(b)\le C_K\ln(b+2).
\]
All the \(F_\gamma(b)/(b\ln2)\) have the same limit,
equal to \(\inf_{b\ge1} F_1(b)/(b\ln2)\).
\end{lemma}

\begin{proof}
Choose \(P\) within one natural unit of the infimum for
relative entropy. At a uniform word \(w\), put
\(X=-\ln(D P(w,w))\).
Then \(\E e^{-X}\le1\), so \(\E X_-\le1\).
Consequently \(\E X_+\le F_1(b)+2\). Markov's inequality
gives probability at least \(1/(F_1(b)+3)\) to the event
\(X\le F_1(b)+3\). Independent uniform endpoints give
\(F_1(b)\le Kb\ln2\). Apply the preceding cover with
this fraction of good words. It uses \(O_K((b+1)^2)\)
lists, proving the inequality. Concatenating independent
schemes gives subadditivity in \(b\). Dividing a long
block into copies of any fixed block and a bounded remainder
gives the claimed limit for \(F_1\). Squeezing proves the
uniform assertion at all other orders.
\end{proof}

\subsection{A bounded error at the same order}
We prove \eqref{eq:sameorder}, including its uniformity in
the divergence order. Put \(M=2^b\) and \(D=M^K\).
This proof works for \(b=0\) as well.

\smallskip\noindent
\emph{From labels to real variables.}
Use the equal-label smoothing in the proof of
Theorem~\ref{th:rank}. Here \(1/(2\delta)<M\le1/\delta\).
For every matching word \(u\), write \(k_u(x)\) for the
product density of the smoothed outputs. If \(g\) is the
normal target density and \(h=D^{-1}\sum_u k_u\), then
\[
             g\le C^K h,\qquad C=8\pi\sqrt e .
\]
A finite competitor puts mass \(p_u\) on each matching
word \(u\). We may assume every \(p_u>0\). Before applying
the smoothing we are free to permute the labels in each
pair, using the same permutation at its two endpoints.
For such a product permutation \(\pi\), the resulting
density \(p^\pi\) satisfies
\[
 \frac{p^\pi(x)}{g(x)}
   \ \ge\ C^{-K}\sum_u a_u(x)D p_{\pi^{-1}(u)},
 \qquad a_u(x)=\frac{k_u(x)}{D h(x)},\quad\sum_u a_u(x)=1 .
\]
For \(\beta=\gamma-1>0\), apply the convex decreasing function
\(f(y)=y^{-\beta}\), integrate against \(g\), and
average over uniform product permutations. Every preimage
is uniform. Thus
\[
 \E_\pi\int (g/p^\pi)^\beta g
    \le C^{K\beta}\frac1D\sum_u(Dp_u)^{-\beta}.
\]
Fix a permutation doing at least as well as this average.
It is part of the deterministic maps and costs no common
randomness. The same proof uses \(-\ln y\) at order one.
At infinity just use the smallest \(Dp_u\) in the density
bound. This proves the upper estimate without a factor
blowing up as \(\gamma\downarrow1\).

\smallskip\noindent
\emph{From real variables to labels.}
Quantize each coordinate using the index \(\lfloor M\Phi(X)\rfloor\).
Write the target mass function as \(q(u,v)\), with \(U=u\)
on the first sides, \(V=v\) on the others. The vector \(U\) is
uniform on the \(D\) words. In each pair
\(X'=\rho X+\sqrt{1-\rho^2}\,Z\), with \(Z\) an independent
standard normal. For every first word \(u\),
\[
 \E_q[|U_i-V_i|\mid U=u]
 \le 1+\frac{M}{\sqrt{2\pi}}(\delta^2 M+\sqrt2\delta)<2.
\]
Indeed \(\E[|X|\mid U_i=u_i]\le M\E|X|\le M\), other
pairs are independent, and \(\Phi\) is
\(1/\sqrt{2\pi}\)-Lipschitz.

Let \(p(u,v)\) be the quantized law of a finite-cost
competitor. Add independent integer noises with probabilities
\(w(z)=2^{-|z|}/3\) to the second labels, reducing modulo
\(M\). This local operation gives matching masses \(p'_u\)
satisfying
\begin{align*}
 D p'_u&\ge
   \E_q\left[\left.\frac{p(U,V)}{q(U,V)}
               \prod_i w(U_i-V_i)\ \right|\ U=u\right],\\
 -\ln(Dp'_u)&\le K\ln12+
        \E_q[\ln(q/p)\mid U=u].
\end{align*}
The first line uses just one possible noise vector per
\(v\). The second follows by Jensen and the displacement
bound. Average directly at order one, take the maximum
at infinity, or take exponentials after multiplying by \(\beta\), followed
by conditional Jensen at intermediate orders. In each
case the divergence against the matching target is at most
\(K\ln12+D_\gamma(q\Vert p)\). Data processing and
optimization prove the lower estimate.

Combining \eqref{eq:sameorder} with Lemma~\ref{lem:cover}
gives \eqref{eq:uniformrate} and existence of the common
limits in \eqref{eq:rate}. In particular, for every order
and \(0\le\rho<1\),
\[
 B_\gamma(\rho)\ge \chi_0\ln(1/\delta)-K\ln24,\qquad
 \chi_0=\inf_{a\ge1}F_1(a)/(a\ln2).
\]
Here \(\chi_0\le K\) and \(b\ln2>\ln(1/\delta)-\ln2\).
No bounded upper remainder about \(\chi_0\ln(1/\delta)\)
for arbitrary lists has been assumed.

\subsection{Finite entropy characterization}
In fact \(F_1(b)\) is the infimum of \(\TC(Y)\) when
the recoverable \(W_i\) are independent uniform \(b\)-bit
words. For a finite matching target, the candidate may be
taken to have finite input alphabets, a special case of
network cardinality bounds \cite{Rosset}. Indeed, on \(h\)
full output arrays, hold every input law but one fixed.
The output vector is an average in \(\mathbb R^h\).
Approximate it by finite averages and reduce each to at
most \(h+1\) atoms by affine dependence. Repeat for each
input. At these cardinalities only finitely many maps
are possible and the probability simplices are compact,
so the limiting law is also realizable.
Tilting by the target-to-candidate likelihood gives jointly
distributed inputs \(Y\) with total correlation at most the
relative entropy cost. The common words are independent
uniform and recoverable on each side. Conversely, for any
such joint input law, replace it by the product of its
marginals and use the same local maps. Data processing
bounds the relative entropy cost by \(\TC(Y)\). This proves
the finite identity. Since \(R_*=b\ln2\), it also gives
\(\chi\le\chi_0\).

For the other direction fix finite \(Y,W\) as in the
definition of \(\chi\), with law \(\nu\) for \(Y\) and
\(\mu=\bigotimes_j\nu_j\). Thus \(D_1(\nu\Vert\mu)=\TC(Y)\).
Take \(0<R'<R_*\) and \(\eta>0\) so small that
\(|F|R'+\eta<H(W_F)\) for every nonempty \(F\).
For \(n\) independent copies under \(\nu\), retain only
tuples satisfying
\begin{align*}
 \ln(\dd\nu^n/\dd\mu^n)&\le n(\TC(Y)+\eta),\\
 -\ln\Pr_\nu(W_F^n=w_F^n)&\ge n(H(W_F)-\eta)
                                     \quad(F\ne\emptyset).
\end{align*}
In the second line the probability refers to the product
law of the \(n\) copies. The retained mass \(m_n\) tends
to one by the law of large numbers on finite alphabets.
Let \(p_n\) be the resulting subprobability of \(W^n\).
Every projected atom of \(p_{n,F}\) is bounded by
\(e^{-n(H(W_F)-\eta)}\).

The subset conditions on \(R'\) coincide with the
unconditional random-binning conditions of \cite{OSRB}.
We give the estimate for the retained subprobability
explicitly. Map the strings of each label independently to
\(M=2^{\lfloor nR'/\ln2\rfloor}\) bins, drawing an
independent uniform bin for each possible string of each
label. Let \(p'_n\) denote the projected subprobability.
Then
\begin{align}
 \E\left[M^K\sum_z(p'_n(z)-m_n/M^K)^2\right]
   &\le\sum_{\emptyset\ne F\subseteq[K]}M^{|F|}
                           \sum_u p_{n,F}(u)^2\longrightarrow0 .
                    \label{eq:collision}
\end{align}
Indeed two tuples with projection strings equal at exactly
the indices in \(J\) collide with probability \(M^{-|[K]\setminus J|}\).
After multiplying by \(M^K\), expand
\(M^{|J|}=\sum_{F\subseteq J}(M-1)^{|F|}\).
The empty term cancels and the remaining terms give
\eqref{eq:collision}. The projected atom bounds make every
term decay. Fix bin assignments for which the sum of absolute
differences tends to zero, by Cauchy--Schwarz.
At least half the output words then have retained probability
at least \(1/(2M^K)\) for all large \(n\).

Now use independent sources with law \(\mu^n\). Both sides
of each split apply the fixed bin assignment to their own
decoded label strings. Extend the decoders arbitrarily
off the original support. On the retained set the decoded
bins match and the change of measure costs at most
\(e^{n(\TC(Y)+\eta)}\). Thus at least half the matching
words receive probability at least
\(e^{-n(\TC(Y)+\eta)}/(2M^K)\) under the independent source
scheme. The covering argument costs only \(O_K(\ln n)\)
additional natural units. Divide by \(\ln M\), let \(n\)
grow, then take \(\eta\downarrow0\) and \(R'\uparrow R_*\).
This yields \(\chi_0\le\TC(Y)/R_*(W)\).
Taking the infimum finishes Theorem~\ref{th:rate}.
\hfill\(\square\)

For fixed finite inputs \(Y\), the label for each split may
be chosen canonically. Form the bipartite support graph of
\(Y_{A_i}\) against \(Y_{A_i^c}\) under their joint law.
As in the common-part construction of \cite{GK}, the
connected component of the observed edge is determined
from either endpoint. Any label recoverable on both sides
is constant on such a component by propagation along the
edges. Replacing it by the component index can only increase
all joint label entropies. Thus the infimum for \(\chi\)
can be written entirely in terms of a finite input law and
its support components. The formula does not give a uniform
cardinality bound for optimizing that law.

\subsection{The exact value for linear input laws}
The real rank parameter \(\tau\) also has an entropy
interpretation. Restrict the last infimum in
\eqref{eq:rate} to input laws \(Y\) obtained by linear
maps of a uniform finite-dimensional vector over a finite
field, allowing the field and the dimension to vary.
The recovering functions for the \(W_i\)'s can still be
arbitrary.

\begin{proposition}\label{prop:linear}
The restricted infimum is \(\tau\), and is attained.
\end{proposition}

\begin{proof}
Let the uniform vector be over a field of size \(q_0\),
and let \(V_j\) be the row space of the observation at
source \(j\). The addition map from the external direct
sum of these spaces to their sum has kernel \(K_0\) of
dimension \(\TC(Y)/\ln q_0\), by the entropy of a uniform
linear image. The common linear forms for split \(A\)
span the space
\[
       \left(\sum_{j\in A}V_j\right)\cap
       \left(\sum_{j\notin A}V_j\right)
        =\left\{\sum_{j\in A}v_j:\ (v_1,\ldots,v_m)\in K_0\right\}.
\]
Every label recoverable on both sides is a function of
these common forms. Indeed, as a function of the original
uniform vector it is invariant under the observation kernel
of each side, hence under their sum. The annihilator of that
sum is exactly the displayed intersection.

For a sublist \(F\), the maps \(K_0\to\sum_j V_j\)
on the right span a space of dimension at most \(d(F)\).
They depend linearly on the cut incidence rows, and rank
over the finite field cannot exceed the real rank of the
integer matrix, by minors. The joint dimension of their
images is therefore at most \(d(F)\dim K_0\).
Consequently \(|F|R_*(W)\le H(W_F)\le d(F)\TC(Y)\).
Taking the largest ratio proves the lower bound.

For attainment, take the finite-field batches from
Theorem~\ref{th:rank}, choosing a positive integer \(b\)
so that \(b\tau\) is integral. Condition all source inputs
on zero total in every batch. Their joint law is uniform
on a linear subspace, and each source retains its uniform
marginal. Total correlation is exactly \(b\tau\ln p_0\).
The common labels are independent, each uniform on \(b\)
field digits, so \(R_*=b\ln p_0\). This proves attainment.
\end{proof}

Thus for fixed lists, a strict inequality \(\chi<\tau\),
if it occurs, must use an input law outside this linear
class. This distinction concerns the auxiliary joint law
in the entropy formula. The generating sources of every
competing law in the original divergence problem remain
independent.

\section{A sharper entropy bound and a limit of submodularity}
\label{sec:packing}

This section improves the lower bound from one to \(8/7\)
in the six-source example. We also give an integer certificate
that this is the best possible conclusion from the basic
Shannon inequalities on the six inputs and four labels alone.
The true coefficient may be larger.

\subsection{Conditioning on source blocks}
Write \(W\) for the vector of all recoverable labels in a list
and \(T=\TC(Y)\). Say \(u\) is a bound for this list if
\(H(W)\le uT\) for all finite joint input laws. For instance
the number of distinct nontrivial unordered splits is a bound.
Indeed the tuple of all labels for one split is a common
function, so its entropy is at most \(I(Y_A;Y_{A^c})\le T\).
Trivial splits contribute only constants.

For \(S\subseteq[m]\) let \(u_S\) be any such bound after
deleting the sources in \(S\) from both sides of every split,
retaining multiplicities. We can use zero when the list
becomes trivial.

\begin{proposition}\label{prop:pack}
Suppose \(a_S\ge0\) satisfy \(\sum_{S\ni j}a_S\le1\)
for each source \(j\) and \(a=\sum_S a_S>1\).
Then
\begin{equation}\label{eq:packing}
 (a-1)H(W)+\sum_S a_S(1+u_S)\TC(Y_S)
       \le \left(1+\sum_S a_S u_S\right)T .
\end{equation}
In particular \((1+\sum_S a_S u_S)/(a-1)\) is a bound
for the original list. The statement also applies to
any sublist with its own choices of \(u_S\) and \(a_S\).
\end{proposition}

\begin{proof}
On conditioning on \(Y_S\), each label can still be
recovered from either side of its reduced split, with the
fixed values used as parameters. Therefore
\[
 H(W\mid Y_S)
   \le u_S\left[\sum_{j\notin S}H(Y_j\mid Y_S)
                      -H(Y_{S^c}\mid Y_S)\right]
   \le u_S\big(T-\TC(Y_S)\big).
\]
Use the chain rule in a fixed order of the sources. Since
conditioning decreases entropy,
\begin{align*}
 I(W;Y_S)+\TC(Y_S)
 &=\sum_{j\in S}H(Y_j)-H(Y_S\mid W)\\
 &\le\sum_{j\in S}\big(H(Y_j)-H(Y_j\mid W,Y_{<j})\big).
\end{align*}
Weight by \(a_S\) and sum. All the charges on the right
are nonnegative and each is counted at most once, giving
at most \(T+H(W)\), since \(W\) is a function of \(Y\).
Substitute \(I(W;Y_S)=H(W)-H(W\mid Y_S)\) and apply the
first inequality.
\end{proof}

\subsection{One choice from each pair}
Take \(g\ge2\) disjoint pairs of sources. Each split selects
one source of each pair on the first side and all the
remaining sources on the second. Use all \(K=2^{g-1}\)
unordered splits, each once. Write \(\chi_g\) for
\eqref{eq:rate} on this list.

\begin{corollary}\label{cor:transversal}
For every \(g\ge2\),
\[
       \frac{2^{g-1}}{3g/2-1}\le\chi_g
                \le\frac{2^{g-1}}{g}=\tau .
\]
In particular for \(g=3\) the interval is \([8/7,4/3]\).
The two bounds for the six-source example imply, uniformly
over all orders,
\[
 \tfrac87\ln(1/\delta)-O(1)\le B_\gamma(\rho)
     \le\tfrac43\ln(1/\delta)+O(1),\qquad
 B_\gamma^{\rm G}(\rho)=2\ln(1/\delta)+O(1).
\]
\end{corollary}

\begin{proof}
For \(g=2\) there are just two splits, giving the bound
\(u_2=2\). Deleting both sources of one pair gives the list
for \(g-1\) with each split repeated twice. Repetitions
may always be merged into tuple labels. Use the \(g\)
disjoint pairs as the sets in Proposition~\ref{prop:pack}
with weight one. Then
\[
       u_g=\frac{1+g u_{g-1}}{g-1}=\tfrac32 g-1
\]
is a bound by induction. Since \(K R_*(W)\le H(W)\),
this proves the lower estimate by Theorem~\ref{th:rate}.

Modulo constants the incidence rows are proportional
to the vectors \((1,\pm1,\ldots,\pm1)\) in the independent
directions given by within-pair contrasts. Their real rank
is \(g\). Independently flipping signs in the last \(g-1\)
coordinates acts transitively on the rows. A uniformly
transformed basis meets a fixed sublist \(F\) in
\(g|F|/K\) elements on average and at most \(d(F)\) in any
realization. Thus \(\tau=K/g\). Apply
Theorems~\ref{th:rank} and~\ref{th:rate}, using the
bounded lower remainder after \eqref{eq:sameorder}.
For the original six sources the pairs are
\(\{1,6\},\{2,5\},\{3,4\}\).
\end{proof}

In the six-source proof one can work directly. Write \(A,B,C\)
for the three blocks of two inputs. Given \(A\), the four
labels fall into two groups, each recoverable across one
split of \(B,C\). Hence \(H(W\mid A)\le2T\), and likewise
for the other two blocks. On the other hand
\[
 I(W;A)+I(W;B)+I(W;C)\le H(W)+T.
\]
Adding gives \(2H(W)\le7T\). Four independent uniform
labels of entropy \(b\ln2\) force \(T\ge(8/7)b\ln2\).

\subsection{An exact certificate for the Shannon relaxation}
A polymatroid here means a normalized monotone submodular
function on subsets of ten variables. Its values serve as
formal joint entropies. Requiring a label to be determined
by a set means that adding the label does not increase
the value of that set. A certificate of this kind need
not come from random variables.

\begin{proposition}\label{prop:shannon}
For \(g=3\) allow all such formal entropies satisfying the
two recoveries per label. Even if the four labels must be
independent with entropy seven each, the least possible
formal total correlation of the inputs is eight.
\end{proposition}

\begin{proof}
The preceding direct bound uses only monotonicity,
submodularity and the stated functional dependencies.
In particular the reduction given a block only uses that
a common function has conditional entropy bounded by the
conditional mutual information of the two sides. This
inequality follows by adjoining the common function on
both sides and applying conditional submodularity.
It remains to give a certificate attaining eight.

Call the six sources \(A,a,B,b,C,c\), paired by case.
The four labels \(0,1,2,3\) correspond to the triples
\(ABC,aBC,AbC,abC\) and their respective complements.
Let \(G_0\) be the 48 permutations obtained by permuting
the three pairs and independently exchanging members in
each. They act on the labels by the induced permutations
of unordered splits. Let \(E\) be the set of ten variables.
For a subset \(S\), let \(w(S)\) count six per source and
seven per label. Form the following list of pairs \((F,t)\),
including every image of each row under \(G_0\).
\[
 \begin{array}{c|rrrrrrr}
 F&\emptyset&AaBb&ABC0&Aa01&AaBC01&bC01&E\\
 t&0&22&18&20&24&24&28\\
 \text{orbit size}&1&3&8&6&12&12&1
 \end{array}
\]
Define the integer function
\begin{equation}\label{eq:formalpoly}
       h(S)=\min_{(F,t)}\big(t+w(S\setminus F)\big).
\end{equation}
The following short enumeration gives all the needed
checks. The normalization and monotonicity also follow directly
from the formula. The notation \(S+i\) means \(S\cup\{i\}\).
\begin{quote}
For each of the \(2^{10}\) subsets \(S\), compute the
minimum of the 43 numbers in \eqref{eq:formalpoly}. Check
\(h(\emptyset)=0\). For every \(i\notin S\) check
\(h(S+i)\ge h(S)\). For every unordered pair of distinct
\(i,j\notin S\), compute
\[
 h(S+i)+h(S+j)-h(S)-h(S+i+j).
\]
The minimum over the \(45\cdot256=11520\) differences
is zero. For each label \(\ell\) and each of its two triples \(D\)
check \(h(D)=h(D+\ell)=18\). For each subset of
labels check \(h(S)=7|S|\). Finally each source has value
six and their union has value 28.
\end{quote}
An executable integer calculation is supplied in
\code{packing}. The pair differences imply
submodularity by adding one element at a time. The formal
total correlation is \(6\cdot6-28=8\), as required.
\end{proof}

The conclusion is limited to the ten-variable Shannon
relaxation. No entropic realization or approximation of
\eqref{eq:formalpoly} is provided. Proposition~\ref{prop:linear}
rules out attaining this ratio by uniform linear input
laws over any finite field, even with nonlinear decoding.
In particular the value of \(\chi_3\) within
\([8/7,4/3]\) remains open here.

\section{What the coefficients leave undetermined}
The local expansion distinguishes incidence at the level
of the overlap graph. Its eighth-order information is enough
for that purpose under separate pair perturbations. Even
the infinite sequence cannot detect the extra common-source
structure responsible for the Catalan separation. For
one common perturbation the mixed coefficients need not be
available individually.

There are two further limitations. First, the factorial
remainder estimate neither implies convergence nor supplies
a lower bound on the exponentially small difference between
two particular designs. Second, the variational formula
for \(\chi\) does not determine whether finite-field linear
inputs suffice in general. The six-source certificate in
Section~\ref{sec:packing} isolates the gap between what
submodularity alone implies and what is attained by linear
input laws.

\clearpage
\section*{Computations and provenance}
Run \code{verify} with Python 3.9 or later. The program
\code{finite} checks the finite tree construction.
The module \code{series} and the program \code{inverse} implement
the connected-kernel recursion in a Hermite basis.
An independent calculation in \code{moments} uses ordinary
monomials and Gaussian integration by parts to check all
eight rows of the mixed moment table. The programs \code{rank}, \code{rate} and \code{packing}
check ranks, finite-label comparisons and the ten-variable
polymatroid certificate, respectively. These use the standard library
only. The finite recursions test coefficient identities.
They do not prove the asymptotic error estimates.

\smallskip\noindent
\emph{Use of artificial intelligence.}
OpenAI Codex was used extensively to develop the mathematical
arguments, derive and test coefficient formulas, construct
examples, draft and revise the text, and write and run the
accompanying programs. The statement about the entropy
certificate concerns a finite polymatroid calculation.
No formal verification or external peer review is claimed.

\end{document}